\documentclass[12pt]{article}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={The derived counit of the diagrammatic nerve and the dimension-four threshold},
  pdfauthor={Chen Chen and Zhenyu Sun},
  pdfsubject={Higher category theory},
  pdfkeywords={Diagrammatic nerve, stricter categories, derived counit, cup products}
}
\definecolor{ink}{RGB}{26,66,105}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathcal D}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\sSet}{\mathsf{sSet}}
\newcommand{\Nd}{N_{\mathrm d}}
\newcommand{\Ns}{N_{\mathrm{St}}}
\newcommand{\Mol}{\mathrm{Mol}/}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\Ho}{\mathrm{Ho}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\incl}{\hookrightarrow}
\newcommand{\paste}[1]{\mathbin{\#_{#1}}}
\newcommand{\val}[1]{\lvert #1\rvert}
\newcommand{\red}[1]{\overline{#1}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\sh}{^{\sharp}}
\newcommand{\iso}{\cong}
\newcommand{\RP}[1]{\widehat{#1}}

\title{The derived counit of the diagrammatic nerve\\and the dimension-four threshold}
\author{Chen Chen and Zhenyu Sun\thanks{Zhenyu Sun was primarily responsible for revising the manuscript.}}
\date{}

\begin{document}
\maketitle
\vspace{-1.6em}

\begin{abstract}
Chanavat conjectured that the derived counit of the diagrammatic nerve is an acyclic fibration for every stricter $n$-category. We prove that this holds exactly for~$n\le3$. Before truncation the counit solves every globular lifting problem through dimension four. The key step is to represent a $2$-cell by a pasting with prescribed boundary paths, including specified identity edges. For~$n\ge4$ the cup square yields a map from the nerve of~$B^2\F_2$ to that of~$B^4\F_2$ outside the image of the derived nerve. We exhibit the first failed lift in dimension five. Two labelled $4$-simplices in the Street nerve of~$B^2\N$ give an integral cycle of minimum support pairing to one with the cup square. Reading their faces in pasting order gives a single pair of parallel $4$-cells that works over every field.
\end{abstract}

\begingroup
\linespread{0.85}\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:main}

Let~$a,b$ be composable nonidentity arrows in a strict $2$-category~$C$. Its diagrammatic nerve records the path~$ab$ and the single edge labelled by its composite. In the free stricter category generated by the nondegenerate labelled atoms, the two presentations give distinct arrows. The polygon labelled by the identity of the composite gives a $2$-cell between them. Can one reconcile choices of presentation in every dimension while keeping the prescribed boundary fixed?

Let~$n\in\N\cup\{\omega\}$, where~$0\in\N$. Denote by~$\T_n$ the folk model category of \emph{stricter} $n$-categories and by~$\D_n$ the unmarked model category of diagrammatic $(\infty,n)$-categories. A stricter category is a strict category satisfying additional pasting conditions for regular directed complexes. The two notions coincide through dimension three~\cite[Definition 2.13, Proposition 2.59 and Theorem 2.66]{C}. Chanavat constructs a Quillen adjunction~\cite[§4.18 and Theorem 4.21]{C}
\begin{equation*}
 L_n=\tau_n\Mol(-)\colon\D_n\rightleftarrows\T_n:\!\Nd\,.
\end{equation*}
Here~$\tau_n$ is truncation, with~$\tau_\omega=\id$. On an atom~$U$ the nerve is given by~$\Nd C(U)=\Hom_{\T_\omega}(\Mol U,C)$, regarding~$C$ as an $\omega$-category with only identities above dimension~$n$~\cite[Remark 4.19]{C}. All objects of~$\T_n$ are fibrant and all objects of~$\D_n$ are cofibrant~\cites[Theorem 4.4]{C}[Theorem 1.14 and §3.27]{CHM}. Thus the ordinary counit
\begin{equation*}
 e_{n,C}\colon Q_nC=\tau_n\Mol(\Nd C)\longrightarrow C
\end{equation*}
represents the derived counit. The first conjecture on page~5 of~\cite{C} asks whether this map is always an acyclic fibration.

For a commutative monoid~$M$ and~$k\ge2$, write~$B^kM$ for the strict category with one object, only identities below dimension~$k$, the elements of~$M$ as $k$-cells, and only identities above. Composition at each level~$j<k$ is addition. We use reflexive notation, so a lower-dimensional cell may also denote an iterated identity.

\begin{theorem}\label{thm:threshold}
For a fixed~$n\in\N\cup\{\omega\}$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For every~$C\in\T_n$, the counit~$e_{n,C}$ is an acyclic fibration.
\item The derived diagrammatic nerve is fully faithful on the underlying $\infty$-categories.
\item The induced functor on homotopy categories is fully faithful.
\item $n\le3$.
\end{enumerate}
For every~$n\ge4$, including~$\omega$, the functor on homotopy categories fails to be full on the pair~$B^2\F_2,B^4\F_2$, and~$e_{n,B^2\F_2}$ is not a weak equivalence.
\end{theorem}

The failure of fullness has a $4$-dimensional target. Why does the corresponding lifting problem occur one dimension higher? To make this precise, let~$G_j$ be the free $j$-globe and~$\partial G_j$ its boundary. A \emph{lift in dimension~$j$} is a lift against~$\partial G_j\incl G_j$, truncated by~$\tau_n$ in~$\T_n$. For finite~$n$, the test in dimension~$n+1$ says that parallel $n$-cells with the same image must agree.

\begin{theorem}\label{thm:first}
For every stricter $\omega$-category~$C$, the counit~$e_{\omega,C}$ has all globular lifts in dimensions zero through four. Let~$4\le n\le\omega$, let~$C\in\T_n$ and let~$R$ be a commutative ring with unit. Suppose there is a strict functor~$p\colon C\to B^2R$ such that~$p(\beta)^2\ne0$ for some $2$-cell~$\beta\colon\one_z\Rightarrow\one_z$ at an object~$z$. Then the first failed globular lifting problem for~$e_{n,C}$ occurs in dimension five. In particular this holds for~$C=B^2\F_2$.
\end{theorem}

The free strict $2$-category~$B^2\N$ connects the two assertions. Ara and Maltsiniotis used it to distinguish Street homology from polygraphic homology~\cite[§4.5.2]{G}. Although~$B^2\N$ has no generators above dimension two, its Street nerve has the homotopy type of~$\CP^\infty$. For the role of cells on identity arrows in the classifying spaces of free strict $2$-categories, see~\cite{S}. In Section~\ref{sec:obstruction} we use~$B^2\N$ to test a map between two other nerves. Pulling the cup square back to this free source excludes even a derived strict representative.

The lifting argument starts with a different feature of identity arrows. In a labelled shape an identity still occupies an edge. In the category generated by the nerve that edge disappears. Sections~\ref{sec:present} and~\ref{sec:normal} show how to put back exactly the edges needed for pasting, and how to compare the resulting presentations without changing their value. Section~\ref{sec:lifts} uses these comparisons to lift $4$-cells, then proves both theorems by truncation and a pullback over~$F_1$. Section~\ref{sec:five} characterizes the classes with target~$B^4A$ that descend through the counit.

The last step is to specify an actual boundary for the missing lift. In the Street nerve of~$F_1$ we choose two $4$-simplices whose alternating boundaries coincide after degeneracies are removed. Their difference pairs to one with the integral cup square. The two principal cells have different globular boundaries. In Sections~\ref{sec:faces}--\ref{sec:pairing} we compute the order in which their tetrahedra act and use identities to obtain a parallel pair. If~$p$ sends the chosen $2$-cell to~$a$, the difference on this pair is exactly~$a^2$.

\subsection{Labelling an atom}\label{sec:extension}

The shapes we use to prescribe boundaries are oriented graded posets. For each~$i$ a shape~$U$ has input and output boundaries~$\partial_i^-U,\partial_i^+U$ of dimension at most~$i$. Write~$\partial_i U$ for their union, with~$\partial_{-1}U=\varnothing$. A molecule~$U$ is \emph{round} if
\begin{equation*}
 \partial_i^-U\cap\partial_i^+U=\partial_{i-1}U
 \qquad(0\le i<\dim U)\,,
\end{equation*}
where we abbreviate~$\partial_{\dim U-1}U$ to~$\partial U$.

Molecules are built from points by two operations~\cite[§§1.17--1.24]{HK}. The pasting~$U\paste j V$ identifies the output $j$-boundary of~$U$ with the input $j$-boundary of~$V$. We read pastings in traversal order. The other operation glues two round $d$-molecules along their common signed boundary and adjoins a single $(d+1)$-cell from the first to the second. This produces an atom. In general an atom is a molecule with a greatest face, and a regular directed complex is an oriented graded poset in which the closure of every face is an atom.

A diagrammatic set is a presheaf on atoms and cartesian maps. A labelling of a regular directed complex~$P$ in~$\Nd C$ is a compatible family of strict functors on the closures of its faces. The stricter condition says precisely that these assemble uniquely into a strict functor~$\Mol P\to C$~\cite[§§2.13--2.15, Corollaries 2.22--2.23]{C}. For a molecule~$U$, the principal cell of~$\Mol U$ is represented by the identity embedding~$U\to U$. Its image under the labelling is the \emph{value} of the diagram in~$C$. Taking values respects pasting.

For a $d$-atom~$U$ with~$d>0$, the following is the globe case of the subdivision pushout~\cite[Comment 2.31 and Corollary 2.34]{C} in~$\T_\omega$.
\begin{equation}\label{eq:pushout}
\begin{tikzcd}[column sep=large,row sep=large]
\partial G_d \arrow[r,hook] \arrow[d] & G_d \arrow[d]\\
\Mol(\partial U) \arrow[r,hook] & \Mol U \,.
\end{tikzcd}
\end{equation}
The left arrow selects the composite input and output. Thus a labelling of the boundary extends uniquely once we specify a $d$-cell between its two values.

Here is a direct proof in this case. Cells of~$\Mol U$ are local embeddings of molecules into~$U$, up to isomorphism of the domain~\cite[§§2.6--2.7]{C}. A local embedding restricts to an isomorphism on the closure of each face onto the closure of its image. In particular it preserves signed cover relations~\cite[§1.42]{HK}.

For any molecule~$V$ of dimension greater than~$j$, some $j$-face of~$\partial_j^-V$ is an input facet of a $(j+1)$-face in~$V$. To see this, induct on the construction of~$V$~\cites[§§1.14--1.24]{HK}[p.~7]{CHS}. For an atom of dimension~$j+1$ take any input facet. For a higher atom apply induction to its input boundary. In a nontrivial pasting at level~$k$, use the first factor if~$j\le k$. If~$j>k$, use a factor of dimension greater than~$j$, since its input $j$-boundary lies in that of the pasting. Dually the output boundary contains an output facet.

No $j$-face of~$\partial_j^+U$ is an input facet in~$U$. If a local embedding~$V\to U$ with~$\dim V>j$ followed~$\id_U$ at level~$j$, it would send the input facet just found into~$\partial_j^+U$, a contradiction. Dually no nonunit can precede~$\id_U$. A local embedding into~$U$ meeting its top face must now be~$\id_U$. Indeed this holds for an atomic domain by the closure condition, and a nontrivial pasting would have a factor meeting the top face, contrary to the preceding observation by induction. Thus~$\Mol U$ adds just the principal cell to~$\Mol(\partial U)$, with no further composition constraints. This gives~\eqref{eq:pushout}.

It also suffices to test acyclic fibrations on globes. Indeed, the generating cofibrations in~$\T_n$ are the maps~$\tau_n(\Mol(\partial U)\to\Mol U)$ for all atoms~$U$~\cite[Theorem 4.4]{C}. Globes occur among them, and every other such map is a pushout of a globular one by~\eqref{eq:pushout}, since~$\tau_n$ is a left adjoint. For finite~$n$ the tests above~$n+1$ are automatic, since a parallel pair of identities in those boundaries already coincides.

\section{Cup powers on the diagrammatic nerve}\label{sec:obstruction}

The strict $2$-category~$F_1=B^2\N$ is free on one object and one $2$-cell on its identity arrow. Every strict map from~$F_1$ to~$B^4\F_2$ is zero. On the other hand, the Street nerve of~$F_1$ has the homotopy type of~$\CP^\infty$, whose degree-two generator has a nonzero square. To exploit this discrepancy we must first realize the square by a map of diagrammatic sets and then detect it on~$F_1$. The two steps require different hypotheses on the source.

\subsection{Restriction to simplices}

Write~$[X,Y]_{\mathcal M}=\Hom_{\Ho(\mathcal M)}(X,Y)$ for a model category~$\mathcal M$. Let~$i$ be the inclusion of the oriented simplices among the atoms. Left Kan extension and restriction give a Quillen equivalence
\begin{equation*}
 i_!\colon \sSet \rightleftarrows \D_0:\!i^*
\end{equation*}
for the Kan--Quillen model structure~\cites[Proposition 3.25]{CHS}[Theorem 5.7 and Corollary 5.8]{CHM}. On diagrammatic nerves,~$i^*\Nd C=\Ns C$ is the Street nerve~\cite[p.~5]{C}.

\begin{lemma}\label{lem:restriction}
If~$Y$ is fibrant in~$\D_0$, restriction of representatives defines a map
\begin{equation*}
 \rho_{X,Y}\colon [X,Y]_{\D_n}\longrightarrow [i^*X,i^*Y]_{\sSet}
\end{equation*}
natural in ordinary maps of the indicated objects. It is bijective if~$X$ is also fibrant in~$\D_0$.
\end{lemma}
\begin{proof}
The object~$Y$ is fibrant in every~$\D_n$~\cite[§3.30 and Theorem 3.43]{C}. All these model structures have the same cofibrations, hence the same trivial fibrations. Factor the fold~$X\amalg X\to X$ as a cofibration followed by a trivial fibration. The resulting cylinder computes left homotopy into~$Y$ in each structure, since~$X$ is cofibrant. This gives an identification by the identity on representatives
\begin{equation}\label{eq:common}
 [X,Y]_{\D_n}\iso [X,Y]_{\D_0}\,.
\end{equation}
Precompose in~$\D_0$ with the ordinary counit~$i_!i^*X\to X$ and use the derived adjunction. Under ordinary adjunction a representative~$f$ goes to~$i^*f$. When~$X$ is fibrant in~$\D_0$, this counit represents the derived counit of the Quillen equivalence and is a weak equivalence.
\end{proof}

\begin{lemma}\label{lem:abelian}
Let~$A$ be an abelian group and~$k\ge2$. Then~$B^kA$ is stricter,~$\Nd B^kA$ is fibrant in~$\D_0$, and~$\Ns B^kA$ is naturally the simplicial cocycle model of~$K(A,k)$. The categories~$B^k\N^s$ are stricter as well for~$s\ge1$.
\end{lemma}
\begin{proof}
Consider the augmented directed chain complex with~$\Z$ in degree zero, positive monoid~$\N$ and augmentation the identity. Put~$A$ in degree~$k$, declare all its elements positive, and put zero elsewhere. Steiner's functor~$\nu$ gives~$B^kA$. Indeed, in a globular table the degree-zero entries are forced to be~$1$, and the only free entry is the common value in degree~$k$. For the monoid case use~$\Z^s$ in degree~$k$ with positive monoid~$\N^s$.

By the adjunction~$\lambda\dashv\nu$ and the identification~$\lambda(\Mol P)\iso\overrightarrow{\Z}P$ of~\cite[Propositions 4.13 and 4.16]{HK}, a strict functor~$\Mol P\to B^kA$ amounts to an assignment of elements of~$A$ to the $k$-faces of~$P$. On each $(k+1)$-face the sum on the output facets must equal the sum on the input facets. For the monoid case the coordinates must also be nonnegative. Both the assignments and these equations are local on closed atoms, so every matching family has a unique amalgamation. This proves the stricter condition.

On an oriented $m$-simplex the signed facet sum is the alternating boundary, giving exactly the normalized simplicial cocycles~$Z^k(\Delta^m;A)$. Inclusions restrict the cochain. On a collapsed $k$-face the operator factors through its lower-dimensional image~\cite[Proposition 1.5]{CHS}, so the resulting $k$-identity vanishes under linearization. This proves the natural identification, including degeneracies.

For fibrancy, let~$G$ be any stricter $\omega$-category in which every positive-dimensional cell is strictly invertible for composition in codimension one. By~\cite[Theorems 4.4 and 4.21]{C}, $\Nd G$ is fibrant in~$\D_\omega$ and so has weak composites. Given a labelled $d$-atom~$a\colon u\Rightarrow v$ with~$d>0$, form an atom~$b\colon v\Rightarrow u$ labelled by the inverse of its value, using~\eqref{eq:pushout}. For any round diagram~$w$, let~$E_w$ denote its unit, the partial Gray cylinder relative to the whole boundary, labelled by projection. It is round and evaluates to an identity~\cite[Lemma 1.20 and §1.21]{CHE}. The pasting~$a\paste{d-1}b$ is round as well. Its outside faces meet precisely in the boundary of the common face, and globularity gives the lower intersection conditions. The same holds in the other order. Thus there are comparison atoms
\begin{equation*}
 a\paste{d-1}b\Longrightarrow E_u\,,\qquad
 b\paste{d-1}a\Longrightarrow E_v\,,
\end{equation*}
which we may label by identities using the inverse laws and~\eqref{eq:pushout}. These witnesses are again positive-dimensional labelled atoms. By the coinductive definition of equivalence~\cite[§3.22]{C}, every such atom is an equivalence. Hence~$\Nd G$ is fibrant in~$\D_0$~\cite[§3.30 and Theorem 3.43]{C}. This applies to~$G=B^kA$.
\end{proof}

\subsection{A free source for detecting cup powers}

For~$s\ge1$ the object~$F_s=B^2\N^s$ is cofibrant in~$\T_n$ for~$n\ge2$. Attach one object and~$s$ globular $2$-cells on its identity arrow. Interchange and the common unit make the two compositions coincide and commute. Hence a strict functor out of~$F_s$ amounts to the choice of an object and~$s$ such cells, proving the pushout property also in~$\T_n$. For every abelian group~$A$, fibrancy of~$B^dA$ and uniqueness of the strict map give
\begin{equation}\label{eq:zero}
 [F_s,B^d A]_{\T_n}=\{0\}\qquad(d\in\N,\ 2<d\le n)\,.
\end{equation}

In Lemma~\ref{lem:abelian} the universal cocycle~$\iota_{A,k}(z)=z([0,\ldots,k])$ induces the identity on~$\pi_k$. Indeed a $k$-simplex is just this element of~$A$, with zero boundary, and the cocycle equation on a $(k+1)$-simplex preserves it under homotopy relative to the boundary. For a commutative ring~$R$ with unit let~$u_R=[\iota_{R,2}]$. The normalized Alexander--Whitney cup product gives a simplicial map
\begin{equation*}
 K(R,2)\longrightarrow K(R,2r)\,,\qquad z\longmapsto z^{\smile r}\,.
\end{equation*}
Cup powers commute with every simplex operator. Evaluation on the top simplex gives the pullback~$\iota_{R,2}^{\smile r}$ of~$\iota_{R,2r}$, so this map represents~$u_R^r$~\cite[Theorem 4.57]{H}. By Lemmas~\ref{lem:restriction} and~\ref{lem:abelian} it determines a unique class
\begin{equation*}
 \theta_{R,r}\in[\Nd B^2R,\Nd B^{2r}R]_{\D_n}\qquad(r\ge2)\,.
\end{equation*}
We use the same notation for all~$n$ by~\eqref{eq:common}. For a ring map~$f\colon R\to S$, applying~$f$ to the coefficients commutes with the cup power on each simplex. Since~$\Nd B^2R$ and~$\Nd B^{2r}S$ are fibrant in~$\D_0$, injectivity of~$\rho$ gives
\begin{equation*}
 [\Nd B^{2r}f]\circ\theta_{R,r}=\theta_{S,r}\circ[\Nd B^2f]\,.
\end{equation*}

A \emph{bubble} in~$C$ is a nonidentity $2$-cell~$\beta\colon\one_z\Rightarrow\one_z$. It determines a strict functor~$j_\beta\colon F_1\to C$ sending the generator to~$\beta$.

\begin{proposition}\label{prop:power}
Suppose~$C\in\T_n$, $r\ge2$ and~$2r\le n$. Let~$p\colon C\to B^2R$ be a strict functor such that~$p(\beta)^r\ne0$ for some bubble~$\beta$. Then~$(\Nd p)^*\theta_{R,r}$ lies outside the image of
\begin{equation*}
 [C,B^{2r}R]_{\T_n}\longrightarrow[\Nd C,\Nd B^{2r}R]_{\D_n}\,.
\end{equation*}
In particular,~$e_{n,C}$ is not a weak equivalence.
\end{proposition}
\begin{proof}
Restrict along~$j=j_\beta$. By naturality of the derived nerve the following square commutes.
\begin{equation*}
\begin{tikzcd}[column sep=large,row sep=large]
{[C,B^{2r}R]_{\T_n}}
  \arrow[d,"j^*"'] \arrow[r] &
{[\Nd C,\Nd B^{2r}R]_{\D_n}}
  \arrow[d,"(\Nd j)^*"]\\
{[F_1,B^{2r}R]_{\T_n}} \arrow[r] &
{[\Nd F_1,\Nd B^{2r}R]_{\D_n}}
\end{tikzcd}
\end{equation*}
The lower left group vanishes by~\eqref{eq:zero}. Put~$a=p(\beta)$. The monoid map~$\N\to R$ taking~$1$ to~$a$ factors through~$\Z$. Lemma~\ref{lem:restriction} therefore sends the restriction of our class to the composite
\begin{equation}\label{eq:detect}
 \Ns F_1\xrightarrow{\ \simeq\ } K(\Z,2)
 \xrightarrow{\,1\mapsto a\,} K(R,2)
 \xrightarrow{\,u_R^r\,} K(R,2r)\,.
\end{equation}
The first map, induced by the inclusion~$\N\incl\Z$, is a weak equivalence by the proof of~\cite[Theorem 4.9 and Example 4.10]{A}. On~$K(\Z,2)\simeq\CP^\infty$ the last two maps represent~$a^r\xi^r$, where~$\xi$ comes from~$[\iota_{\Z,2}]$ by change of coefficients. The integral cohomology ring is polynomial on this generator~\cite[Theorem 3.12]{H}, and the cellular groups are free and concentrated in even degrees. Thus~$H^*(\CP^\infty;R)=R[\xi]$ and~$a^r\xi^r\ne0$.

For this detection step we only need~$\rho$ to send zero to zero. The square excludes our class from the image even if~$C$ is not cofibrant. Finally, the derived adjunction identifies the comparison for any~$D\in\T_n$ with
\begin{equation}\label{eq:adj}
 [C,D]_{\T_n}\xrightarrow{\,e_{n,C}^*\,}[Q_nC,D]_{\T_n}
 \iso [\Nd C,\Nd D]_{\D_n}\,.
\end{equation}
A weak equivalence~$e_{n,C}$ would make this a bijection.
\end{proof}

\subsection{The finite example and free strict categories}

Take~$C=B^2M$ for a commutative monoid~$M$, which is stricter by~\cite[Theorem 2.66]{C}. Every nonzero additive homomorphism~$\chi\colon M\to\Bbbk$ to a field supplies~$p=B^2\chi$ in Proposition~\ref{prop:power} for all~$r\ge2$ with~$2r\le n$. In particular, for~$M=\F_2$, $\chi=\id$ and~$r=2$, the test is
\begin{equation*}
 \Nd B^2\N\longrightarrow\Nd B^2\F_2
 \xrightarrow{\ \theta_{\F_2,2}\ }\Nd B^4\F_2\,.
\end{equation*}
The middle object is the nerve of a strict $2$-groupoid with just two $2$-cells. Its square class pulls back to a class detected already on~$\CP^2\subset\CP^\infty$, since~$\langle \xi^2,[\CP^2]_{\F_2}\rangle=1$.

\begin{corollary}\label{cor:bubbles}
If a free strict $2$-category~$C$ contains a bubble, then~$e_{n,C}$ is not a weak equivalence for any~$n\ge4$. Moreover, for~$s\ge1$, $r\ge2$ and~$2r\le n$, the group~$[\Nd F_s,\Nd B^{2r}\Z]_{\D_n}$ contains a direct summand isomorphic to~$\Z^{\binom{s+r-1}{r}}$ that meets the image of the comparison only in zero.
\end{corollary}
\begin{proof}
Choose a generating $2$-cell occurring~$m>0$ times in an expression for the bubble. Send it to~$1\in\mathbb Q$ and the other generators in dimension two to zero. Freeness gives a functor~$C\to B^2\mathbb Q$ taking the bubble to~$m$. Apply Proposition~\ref{prop:power} with~$r=2$.

For the integral assertion, let~$h\colon F_s\to B^2\Z^s$ be induced by inclusion and put~$Y=\Nd B^{2r}\Z$. Consider
\begin{equation*}
 [\Nd B^2\Z^s,Y]_{\D_n}
 \xrightarrow{\ (\Nd h)^*\ }[\Nd F_s,Y]_{\D_n}
 \xrightarrow{\ \rho\ }H^{2r}(\Ns F_s;\Z)\,.
\end{equation*}
These maps are additive since~$Y$ is an abelian group object and restriction preserves addition. The first group is~$H^{2r}((\CP^\infty)^s;\Z)$ by Lemmas~\ref{lem:restriction} and~\ref{lem:abelian}. The composite is an isomorphism because the Street nerve preserves products and~$\Ns h$ is a product of the weak equivalences in~\eqref{eq:detect}. Composing~$\rho$ with the inverse of the composite splits the first map. The monomials of total degree~$r$ in the~$s$ degree-two generators give the stated rank by the K\"unneth formula. Now use~\eqref{eq:zero}.
\end{proof}

\section{Diagrams with prescribed boundary paths}\label{sec:present}

We turn to the lifting problem. Fix a stricter $\omega$-category~$C$ and write
\begin{equation*}
 X=\Nd C\,,\qquad Q=\Mol X\,,\qquad e=e_{\omega,C}\colon Q\longrightarrow C\,.
\end{equation*}
A labelled molecule~$P\colon U\to X$ has two values. We write~$\val P$ for the image of the principal cell under~$\Mol P\colon\Mol U\to Q$ and~$\ev(P)=e(\val P)$ for its value in~$C$. Both respect pasting. In a lift the boundary is prescribed in~$Q$, so a change of diagram must preserve~$\val P$. Equality after applying~$e$ would give too little information.

\subsection{Words, polygons and units}

A diagram of dimension~$d$ is \emph{degenerate} if its labelling factors through a surjective cartesian map to a shape of smaller dimension~\cite[§§1.12--1.13]{CHE}. Its value in~$Q$ is then a $d$-identity, since the functor defining this value factors through the category of molecules of the smaller shape~\cite[Remark 2.26]{C}. In particular, for a round diagram~$P$,
\begin{equation*}
 \val{E_P}=\one_{\val P}\,.
\end{equation*}

\begin{lemma}\label{lem:free}
The $2$-skeleton~$\sigma_2Q$ is the free strict $2$-category with the objects of~$C$, one generating edge for each nonidentity arrow of~$C$, and one generating $2$-cell for each nondegenerate labelled $2$-atom in~$X$. Its generating $2$-cells have boundary paths obtained by deleting identity edges. The $3$-skeleton is generated over~$\sigma_2Q$ by the nondegenerate labelled $3$-atoms.
\end{lemma}
\begin{proof}
For each~$j$, the passage from~$\sigma_{j-1}Q$ to~$\sigma_jQ$ attaches exactly the nondegenerate labelled $j$-atoms~\cite[Definition 2.35 and Corollary 4.7]{C}. By~\eqref{eq:pushout} each attachment is a globe on the specified composites. This is a statement about the skeleta of~$Q$ itself, so higher attachments impose no new relations at this stage. The pushout has the required universal property against every stricter $j$-category by~\cite[§2.29]{C}. For~$j\le3$ these include all strict $j$-categories by~\cite[Theorem 2.66]{C}. Finally, there is just one edge shape, the interval, and its degenerate labellings in~$X$ are precisely the identity arrows of~$C$.
\end{proof}

A \emph{word} is a nonempty string of composable arrows of~$C$. We write~$I_x$ for an actual edge labelled by~$\one_x$, omitting~$x$ when clear. Write~$\red p$ for the path obtained from~$p$ by deleting all these letters. An empty path remembers its object. For instance,~$ab$ and~$aIb$ have the same image in~$Q$ but are different paths of a diagram. Either one could serve as a boundary in a lifting problem. To paste along that boundary we need the same choice on both sides.

A \emph{positive presentation}~$P\colon p\to q$ is a labelled pasting of polygons and paths between words. A polygon is a $2$-atom, with two nonempty boundary paths. A path~$p$ represents the identity~$1_p$. Positivity concerns only the lengths of the words. We identify isomorphic labelled shapes and write~$\otimes$ for~$\paste0$ and~$\cdot$ for~$\paste1$, with the first factor performed first. We use the strict laws for pasting diagrams~\cite[§3.4 and Lemma 3.6]{C}. In particular, when one factor of a defined~$\paste j$ has dimension at most~$j$, it acts as a unit. We use this convention also for higher pastings. By the construction of molecules every labelled $2$-molecule with nonempty $1$-boundaries gives a positive presentation.

An arbitrary presentation need not be round. Its outer paths can share edges, or even coincide. A single unit on the output suffices to separate them. Put
\begin{equation}\label{eq:round}
 \RP P=P\cdot E_q\qquad(P\colon p\to q)\,.
\end{equation}
The outer copy of~$q$ in the cylinder meets the glued copy only at its endpoints. Every intersection with~$p$ must pass through the glued copy, and both endpoints are shared. Thus~$\RP P$ is round, even for~$P=1_q$, and~$\val{\RP P}=\val P$.

\subsection{Realizing a relation by a pasting}

At fixed words let~$\sim$ be the congruence for both compositions generated by
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $S\sim T$ whenever~$S,T$ are the sides of a degenerate labelled $3$-atom,
\item $E_w\sim1_w$ for every word~$w$.
\end{enumerate}
Both preserve the value in~$Q$. We will prove the converse in Section~\ref{sec:normal}. First we need a geometric consequence of the relations. In (b) the path~$1_w$ cannot itself be a two-dimensional face of a $3$-atom. The final cylinder in~\eqref{eq:round} allows us to implement this relation even inside a larger pasting.

\begin{lemma}\label{lem:realize}
If~$P\sim P'\colon p\to q$, there is a labelled $3$-pasting~$\RP P\Rightarrow\RP{P'}$ whose value in~$Q$ is the identity on~$\val P$.
\end{lemma}
\begin{proof}
For (a), use the given atom in its pasting context, with the other factors regarded as identities in dimension three, and append~$E_q$ at level one. For the opposite direction use the top-dimensional dual of the degenerate atom~\cite[§3.13]{C}. Its lower-dimensional labels are unchanged.

For (b), isolate the occurrence of~$E_w$ in a factorization
\begin{equation*}
 A\cdot(1_y\otimes E_w\otimes1_z)\cdot B\,,
\end{equation*}
where either whisker may be absent. Indeed, following the occurrence up its pasting tree, at each horizontal node use exchange to perform the other factor first, leaving its output word alongside the occurrence. Each vertical node adds a prefix or a suffix. The same factorization works with~$1_w$ in place of~$E_w$.

Now~$U=B\cdot E_q$ is round. The interval~$w$ in its input path~$ywz$ is a rewritable submolecule, since it is round and has the same dimension as the path~\cite[p.~7]{CHS}. Removing its interior from~$\partial U$ leaves a closed subset, as the input and output meet only at their endpoints. The partial Gray cylinder relative to this subset gives the left unitor~\cite[§1.22]{CHE}
\begin{equation*}
 U\Longrightarrow(1_y\otimes E_w\otimes1_z)\cdot U\,.
\end{equation*}
Projection through~$U$ makes its value a $3$-identity. Reverse this degenerate diagram if necessary and paste~$A$ at the front.

Finally compose the comparisons at level two. Each intermediate side has exactly the same final cylinder~$E_q$ in the two adjacent steps. The empty derivation gives the identity on~$\RP P$.
\end{proof}

\section{Eliminating identity letters}\label{sec:normal}

The boundary problem has two parts. First, all ways of passing between two words by degenerate polygons must give the same class. Second, these changes of word must respect horizontal units when an entire word reduces to the empty path. We begin by examining the cylinders that move a single identity edge.

\subsection{Moving a deletion past a polygon}

For a letter~$a$ write
\begin{equation*}
 L_a^-\colon Ia\to a\,,\quad R_a^-\colon aI\to a\,,\quad
 L_a^+\colon a\to Ia\,,\quad R_a^+\colon a\to aI
\end{equation*}
for the triangles projecting onto the edge~$a$. The superscripts distinguish deletion and insertion. The triangles~$L_a^+$ and~$R_a^-$ are the left and right unitors on~$a$~\cite[§§1.22--1.23]{CHE}, and the other two are their reverses. When~$a=I$, both deletions are the same constant triangle, and so are both insertions. We denote whiskering by juxtaposition.

\begin{lemma}\label{lem:triangles}
Modulo~$\sim$, each insertion is inverse to the corresponding deletion. For composable letters~$a,b$ the two deletions of the internal~$I$ satisfy
\begin{equation}\label{eq:gap}
 R_a^-b\sim aL_b^-\colon aIb\longrightarrow ab\,.
\end{equation}
\end{lemma}
\begin{proof}
For a degenerate polygon~$D\colon p\to q$ with reverse~$D^\dagger$, the inverted partial Gray cylinders of~\cite[Lemma 1.26 and §§1.27--1.28]{CHE} give degenerate diagrams
\begin{equation*}
 D\cdot D^\dagger\Longrightarrow E_p\,,\qquad
 E_q\Longrightarrow D^\dagger\cdot D\,.
\end{equation*}
They are atoms, since the cylinder over the greatest face of~$D$ is still a greatest face and inversion changes only the orientation. Relations (a) and (b) therefore make~$D^\dagger$ inverse to~$D$.

To locate the internal deletion, read the cylinder on~$ab$ from its lower path to its upper path. The Gray boundary signs~\cite[§1.18]{CHE} give
\begin{equation}\label{eq:gray}
 E_{ab}=(aL_b^+)\cdot(R_a^-b)\,.
\end{equation}
The vertical edge in the diagram is an output of the right triangle and an input of the left one.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,baseline=(current bounding box.center),
 cell/.style={circle,inner sep=1.55pt,fill=black},
 edge/.style={-{Stealth[length=4.5pt]},line width=.58pt}]
 \coordinate (s) at (-2.65,0);
 \coordinate (t) at (2.65,0);
 \coordinate (u) at (0,.90);
 \coordinate (v) at (0,-.90);
 \fill[ink!6] (s)--(u)--(v)--cycle;
 \fill[ink!12] (t)--(u)--(v)--cycle;
 \draw[line width=.58pt] (v)--(t)--(u);
 \foreach \p in {s,t,u,v} \node[cell] at (\p) {};
 \draw[edge,shorten >=2pt] (s)--node[below left] {$a$}(v);
 \draw[edge,shorten >=6pt] (v)--node[below right] {$b$}(t);
 \draw[edge,shorten >=2pt] (s)--node[above left] {$a$}(u);
 \draw[edge,shorten >=6pt] (u)--node[above right] {$b$}(t);
 \draw[edge,ink,shorten >=2pt] (v)--node[right,inner sep=2pt] {$I$}(u);
 \node at (-1.07,0) {$R_a^-$};
 \node at (1.05,0) {$L_b^+$};
 \node[anchor=west] at (3.1,0) {$ab \xrightarrow{\,aL_b^+\,} aIb
                     \xrightarrow{\,R_a^-b\,} ab$};
\end{tikzpicture}
\end{center}
Since~$E_{ab}\sim1_{ab}$, precomposing~\eqref{eq:gray} with~$aL_b^-$ and cancelling the insertion proves~\eqref{eq:gap}.
\end{proof}

For a word~$p$, let~$\ell_p\colon Ip\to p$ and~$r_p\colon pI\to p$ be the deletions at its first and last letter, respectively.

\begin{lemma}\label{lem:natural}
For every positive presentation~$P\colon p\to q$ one has
\begin{equation*}
 \ell_p\cdot P\sim(I\otimes P)\cdot\ell_q\,,\qquad
 r_p\cdot P\sim(P\otimes I)\cdot r_q\,.
\end{equation*}
\end{lemma}
\begin{proof}
Let~$A\colon p\to q$ be one polygon. Take the partial Gray cylinder on~$A$ relative to the closed subset of~$\partial A$ obtained by removing the initial vertex and the first edge of each path. Thus the only vertex that moves is the initial vertex. Its track is labelled~$I$. The tracks of the two first edges are insertion triangles. By the sign rule of~\cite[§1.18]{CHE}, the negative side contains the initial copy of~$A$ and the track of the first output edge, while the positive side contains the final copy and the track of the first input edge. The two sides are therefore
\begin{equation*}
 A\cdot\ell_q^{-1}
 \qquad\text{and}\qquad
 \ell_p^{-1}\cdot(I\otimes A)\,,
\end{equation*}
where the inverse symbols denote the insertion triangles. The cylinder is an atom and its projection is cartesian~\cite[Lemma 1.20]{CHE}. Its labelling is degenerate, so (a) identifies these two sides. Cancelling by Lemma~\ref{lem:triangles} gives the first formula.

If we instead free the terminal vertex and the last edge of each path, the two tracks are deletion triangles. The negative side is~$(A\otimes I)\cdot r_q$ and the positive side is~$r_p\cdot A$. This gives the second formula, including when the polygon is a bigon.

The formulas hold for paths and are preserved by vertical pasting. For a horizontal pasting the left deletion passes the left factor by the first formula and commutes with the right factor by exchange. The right deletion passes the right factor and commutes with the left factor. Induction on the pasting tree finishes the proof.
\end{proof}

\subsection{Uniqueness of changes of words}

A polygon that evaluates to an identity in~$C$ need not be degenerate. For example, take two copies of~$ab$ with both letters nonidentity and label the polygon by the identity of the composite in~$C$. Each path has two edges that would have to survive a projection to lower dimension. We make this restriction precise.

\begin{lemma}\label{lem:reduction}
Every degenerate polygon is congruent to a pasting of insertion and deletion triangles and identities.
\end{lemma}
\begin{proof}
A surjective monotone image of a polygon has a greatest element. Hence a lower-dimensional quotient is a point or an edge. In the point case all labels are pulled back from a single vertex. Merge the input word to one~$I$ and then split it to form the output word~$q$. After appending~$E_q$ to this presentation and to the original polygon, the atom between the two round sides projects to the point~\cite[Proposition 1.4]{CHS}. Relations (a) and (b) identify the two presentations. Here it matters that the whole labelling factors through the point.

Suppose the quotient is an edge~$a$. We recall the two conditions on its projection~$f$~\cites[p.~7]{C}[§1.1]{CHS}. On each signed boundary of each face, the map is onto the corresponding boundary and final. For finite posets this means that the inverse image of each principal upper set there is nonempty and connected in the undirected comparability graph. Also, for every face~$v$ and~$y\le f(v)$ there is~$g\le v$ such that
\begin{equation}\label{eq:cart}
 f(g)=y\,,\qquad \{u\le v\mid f(u)\le y\}=\cl\{g\}\,,
\end{equation}
where~$\cl\{g\}$ is the principal downset. For a monotone map, this condition also implies closedness.

On each of the two paths exactly one edge maps to~$a$, since the fibre of~$a$ there is nonempty, connected and discrete. Call it the distinguished edge. The edges before it collapse to the initial vertex, and those after it to the terminal vertex. At most one edge can collapse to each endpoint \emph{across both paths together}. Two such edges would have no common upper bound over that endpoint in~\eqref{eq:cart}. This is a statement about the shape, even when the label of~$a$ is an identity.

With no extra edges the polygon is~$E_a$, and with one it is a triangle. With two, there is one extra edge at each end. Delete the input extras and then insert the output extras. These two triangles form a round diagram. If the extras lie on the same path the other path has length one. If they lie on opposite paths the intermediate path has length one and the two outer paths share only their endpoints.

Form the comparison atom from the polygon to this two-triangle diagram. Map the top face to~$a$ and use the projections on the two sides, which agree on their common boundary. To check~\eqref{eq:cart} at the top, the two endpoint fibres are precisely the closures of the two exterior extra edges. If both extras lie on the same path, one persists in the intermediate word as an unchanged whisker. If they lie on opposite paths, neither occurs in the intermediate word. Thus there are no new collapsed edges or vertices. The lift of~$a$ is the top face itself. On each $2$-side the distinguished edges and the faces carrying them form a connected zigzag in the comparability graph. The inverse image of the upper set of either endpoint adds only segments incident to this zigzag. This verifies finality in dimension two. Below it the checks are the original path and endpoint projections, and on proper faces the given polygon and triangle maps are cartesian. Thus the comparison is degenerate, and (a) proves the claim.
\end{proof}

\begin{lemma}\label{lem:unique}
If~$\red p=\red q$, the presentations~$p\to q$ made of degenerate polygons and identities form exactly one class modulo~$\sim$. This class is invertible.
\end{lemma}
\begin{proof}
Orient the triangle steps by deletion, always keeping at least one letter. Length decreases, and the only irreducible word reachable from~$p$ is
\begin{equation*}
 p^\circ=
 \begin{cases}
  \red p & \text{if $\red p$ is nonempty},\\
  I_x & \text{if $\red p$ is empty at $x$}.
 \end{cases}
\end{equation*}
Every pair of competing deletions admits a common continuation with equal composites modulo~$\sim$. Disjoint pairs commute by exchange. On the same pair~$II$ the triangles coincide. For overlapping pairs with middle letter~$I$, use~\eqref{eq:gap} on~$aIb$, including~$aII$, $IIb$ and~$III$. If the middle letter is not~$I$, the only overlap is~$IaI$. Its two routes to~$a$ agree by Lemma~\ref{lem:natural} applied to~$R_a^-$,
\begin{equation*}
 \ell_{aI}\cdot R_a^-\sim (I\otimes R_a^-)\cdot\ell_a\,.
\end{equation*}

Induct on length. For two different first steps, reduce their common continuation to~$p^\circ$. The induction hypothesis on both shorter words identifies the given tails with the chosen continuations. Thus all deletion sequences~$p\to p^\circ$ have one class~$d_p$. Each deletion~$f\colon p\to p'$ satisfies~$f\cdot d_{p'}=d_p$, and the corresponding identity for insertions follows by inversion. By Lemma~\ref{lem:reduction} and exchange, every presentation in the statement can be performed as a sequence of whiskered triangles. Its class is therefore~$d_p\cdot d_q^{-1}$, which exists since~$p^\circ=q^\circ$.
\end{proof}

\subsection{Presentations with fixed words}

To recover a strict $2$-category we must allow empty paths as arrows. We use a single identity edge to represent an empty path, so that a presentation can still be pasted to a polygon. The extra edge introduced by this convention is exactly the one removed by Lemma~\ref{lem:natural}.

\begin{proposition}[Prescribed boundary]\label{prop:normal}
For any words~$p,q$ with the same endpoints, taking the value in~$Q$ gives a bijection
\begin{equation*}
 \{\text{positive presentations }p\to q\}/{\sim}
 \ \xrightarrow{\ \val{-}\ }\ 
 \{\,\text{$2$-cells in $Q$ from $\red p$ to $\red q$}\,\}\,.
\end{equation*}
\end{proposition}
\begin{proof}
For a reduced path~$u$ put~$u\sh=u$ if it is nonempty and~$u\sh=I_x$ if it is empty at~$x$. Thus~$p^\circ=(\red p)\sh$. We construct a strict $2$-category~$H$ with the objects of~$C$ and the reduced paths as arrows. A $2$-cell~$u\Rightarrow v$ is a class of presentations~$u\sh\to v\sh$. Vertical composition is pasting. For horizontally composable classes~$P\colon u\Rightarrow v$ and~$P'\colon u'\Rightarrow v'$ define
\begin{equation}\label{eq:star}
 P\ast_0 P'=d_{u\sh (u')\sh}^{-1}
             \cdot(P\otimes P')\cdot d_{v\sh (v')\sh}\,.
\end{equation}
Here~$d_{u\sh (u')\sh}$ ends at~$(uu')\sh$, even when both paths are empty. All operations are defined on classes because~$\sim$ is a congruence.

In a vertical composite the adjacent change of word and its inverse cancel, giving exchange. In a triple horizontal composite the two ways of passing from~$(uu'u'')\sh$ to~$u\sh (u')\sh (u'')\sh$ agree by Lemma~\ref{lem:unique}, and likewise at the output. This proves associativity. For the left unit, the changes of word in~\eqref{eq:star} are precisely the classes represented by the left deletions and their inverses. Thus the required equation is
\begin{equation*}
 \ell_{u\sh}^{-1}\cdot(I\otimes P)\cdot\ell_{v\sh}=P\,,
\end{equation*}
which is Lemma~\ref{lem:natural}. The right unit uses~$r$ in the same way. Cancellation shows that horizontal composition preserves identity $2$-cells. This proves that~$H$ is a strict $2$-category.

Normalize any presentation~$P\colon p\to q$ by setting
\begin{equation*}
 \mathcal N(P)=d_p^{-1}\cdot P\cdot d_q
    \colon \red p\Rightarrow\red q\quad\text{in }H\,.
\end{equation*}
This preserves vertical composition by cancellation. For horizontal composition substitute
\begin{equation*}
 d_{pp'}=(d_p\otimes d_{p'})\cdot d_{p^\circ(p')^\circ}
\end{equation*}
and its output analogue into~\eqref{eq:star}. Both identities follow from Lemma~\ref{lem:unique}, which also shows that every degenerate polygon normalizes to an identity.

Taking values gives a strict functor~$H\to\sigma_2Q$ because all the~$d_p$ have identity values. Conversely, Lemma~\ref{lem:free} gives a strict functor~$\sigma_2Q\to H$ sending a generating edge to its one-letter path and a generating polygon to its normalized class. The composite on~$\sigma_2Q$ fixes all generators. For the other composite, induction on a pasting tree gives the normalized class of the starting presentation, by preservation of composition and the calculation for degenerate polygons. On the chosen words~$u\sh,v\sh$ the normalizing maps are identities. The functors are therefore inverse. Conjugating by~$d_p,d_q$ gives the claimed bijection for the prescribed words.
\end{proof}

\section{Globular lifts through dimension four}\label{sec:lifts}

To lift a $4$-cell we need to place two specified $3$-cells on the boundary of one atom. First we realize each $3$-cell separately. Then we use the injectivity in Proposition~\ref{prop:normal} to make their boundaries agree as diagrams.

\begin{lemma}\label{lem:three}
Every $3$-cell of~$Q$ is the value of a labelled pasting of dimension at most three with nonempty $1$-boundaries. These boundaries can be any words representing its two reduced paths.
\end{lemma}
\begin{proof}
Call such a pasting a $3$-presentation. Once we have one, we can change its two words by prefixing and suffixing pastings of degenerate polygons and paths at level one, using Lemma~\ref{lem:unique}. This preserves its value and the values of its $2$-sides. Proposition~\ref{prop:normal} covers identities on $2$-cells. A generating $3$-cell has its own atom. By Lemma~\ref{lem:free} it remains to prove closure under composition.

At level zero concatenate. At level one first choose identical intervening words and then paste. At level two choose the same input and output words~$p,q$ for both factors. The intervening $2$-sides~$P,P'\colon p\to q$ have equal values in~$Q$, so~$P\sim P'$ by Proposition~\ref{prop:normal}. Append~$E_q$ to both factors at level one. Their values are unchanged and their intervening sides are now~$\RP P,\RP{P'}$. Insert the comparison of Lemma~\ref{lem:realize} and paste at level two. The comparison contributes only an identity in~$Q$.
\end{proof}

\begin{proposition}\label{prop:four}
The counit~$e$ has the right lifting property against~$\partial G_j\incl G_j$ for~$0\le j\le4$.
\end{proposition}
\begin{proof}
In dimensions zero and one use the given point or single arrow, taking the identity for an identity arrow. In dimension two choose nonempty words representing the two prescribed paths in~$Q$. Label the polygon between them by the given $2$-cell of~$C$ using~\eqref{eq:pushout}.

In dimension three, Proposition~\ref{prop:normal} represents the parallel $2$-cells on common words~$p,q$. Append~$E_q$ to both. By~\eqref{eq:round} the resulting diagrams are round, with identical boundary and unchanged values. Form the atom between them and prescribe the given $3$-cell of~$C$ by~\eqref{eq:pushout}.

In dimension four let~$a,b$ be the parallel $3$-cells of~$Q$ and~$c\colon e(a)\Rightarrow e(b)$ the prescribed $4$-cell. By Lemma~\ref{lem:three} choose representatives
\begin{equation*}
 A\colon P_-\Rightarrow P_+\,,\qquad
 B\colon P'_-\Rightarrow P'_+
\end{equation*}
with all four $2$-sides on the same words~$p,q$. Set~$\RP A=A\paste1E_q$ and~$\RP B=B\paste1E_q$. Their $2$-sides are round. Since~$\val{P_\pm}=\val{P'_\pm}$, Proposition~\ref{prop:normal} and Lemma~\ref{lem:realize} give the two vertical comparisons below, each with identity value in~$Q$.
\begin{equation*}
\begin{tikzcd}[column sep=huge,row sep=large,arrows={line width=0.78pt}]
 \RP{P_-}\arrow[r,Rightarrow,"\RP A"] \arrow[d,Rightarrow,"H_-"'] &
 \RP{P_+}\\
 \RP{P'_-}\arrow[r,Rightarrow,"\RP B"'] &
 \RP{P'_+}\arrow[u,Rightarrow,"H_+"']
\end{tikzcd}
\end{equation*}
The two routes~$\RP A$ and~$H_-\paste2\RP B\paste2H_+$ have identical $2$-boundaries and values~$a,b$, respectively. No commutativity is asserted.

Append~$E_{\RP{P_+}}$ to each route at level two. In general, for a pasting~$D\colon S\Rightarrow T$ with round $2$-sides, the new outer copy of~$T$ in~$D\paste2 E_T$ meets~$D$ precisely in~$\partial T$. By globularity~$\partial T=\partial S$, so the new copy meets~$S$ precisely in~$\partial T$. The lower intersection conditions follow from roundness of the sides. If~$\dim D=2$, then~$S=T=D$ and~$D\paste2 E_T=E_T$ is already round. The resulting parallel round diagrams now bound a $4$-atom, which we label by~$c$ using~\eqref{eq:pushout}. Its principal cell in~$Q$ is the desired lift.
\end{proof}

\subsection{Truncation and full faithfulness}

For finite~$n$ and~$C\in\T_n$ we have~$e_{n,C}=\tau_ne_{\omega,C}$ by~\cite[Remark 4.19]{C}. We spell out the quotient description of truncation~\cite[§§2.25--2.29]{C} because an identity can be an endpoint of a nonidentity cell. Given a stricter $\omega$-category~$K$, take its $n$-skeleton and quotient the $n$-cells, including identities, by the congruence generated by
\begin{equation*}
 \partial_n^-z\sim\partial_n^+z\qquad\text{for every $(n+1)$-cell }z\,.
\end{equation*}
These relations are between parallel cells and remain so under composition. Thus lower cells and lower boundaries are unchanged.

To see that the quotient is stricter, use the argument of~\cite[Lemmas 2.27--2.28]{C}. Consider a matching family in the quotient on a regular directed complex~$U$ of dimension at most~$n$. Keep all labels below dimension~$n$ and choose a representative in~$K$ on each $n$-face. Its boundary is already prescribed, so~\eqref{eq:pushout} gives a compatible labelling on each closed $n$-face. For~$n=0$ we simply choose an object over each vertex label. Amalgamate in~$K$ and project to the quotient. This gives the required functor, unique because the closed faces generate~$\Mol U$~\cite[§§2.5--2.7]{C}.

Every functor from~$K$ to an $n$-category identifies the indicated pairs. Conversely, a functor on~$\sigma_nK$ doing so extends uniquely by sending higher cells to identities. This proves the truncation universal property. In particular~$\tau_m\tau_n\iso\tau_m$ naturally for~$m\le n$ by composition of left adjoints. Since the quotient preserves all lower boundaries and is surjective in dimension~$n$, all lifts through dimension~$\min(n,4)$ descend from Proposition~\ref{prop:four}.

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Let~$n\le3$. For the test in dimension~$n+1$, choose representatives in~$Q$ of two parallel $n$-cells of~$\tau_nQ$ with equal image in~$C$. They are already parallel before truncation, since their lower boundaries are unchanged. Lift the identity on their common image by Proposition~\ref{prop:four}, using~$n+1\le4$. The resulting $(n+1)$-cell identifies the representatives in~$\tau_nQ$. This also covers~$n=0$, where there are no lower boundaries to match. Higher tests are automatic. By Section~\ref{sec:extension} the counit is an acyclic fibration.

This proves \textup{(iv)}$\Rightarrow$\textup{(i)}. Under \textup{(i)} the derived counit is invertible, so the derived nerve is fully faithful on homotopy categories. The Quillen adjunction induces an adjunction of underlying $\infty$-categories~\cite[Theorem 2.1]{MG}. Its counit becomes invertible on homotopy categories and is therefore an equivalence. This gives \textup{(ii)}, which implies \textup{(iii)} by passing to components of mapping spaces. For~$n\ge4$, apply Proposition~\ref{prop:power} to~$C=B^2\F_2$, $p=\id$ and~$r=2$. It gives the asserted failure of fullness and shows that~$e_{n,C}$ is not a weak equivalence. This proves \textup{(iii)}$\Rightarrow$\textup{(iv)}.
\end{proof}

\subsection{The first failed lift}\label{sec:transport}

We test the counit over the free source~$F_1$ by pulling back in~$\T_n$ before truncating.

\begin{proof}[Proof of Theorem~\ref{thm:first}]
Proposition~\ref{prop:four} gives the assertion for~$\omega$ and, by truncation, all lifts through dimension four for~$n\ge4$. For the second assertion put~$j=j_\beta\colon F_1\to C$ and~$h=pj\colon F_1\to B^2R$. Form the pullback
\begin{equation*}
\begin{tikzcd}[column sep=large,row sep=large]
 P \arrow[r,"v"] \arrow[d,"u"'] & Q_nC \arrow[d,"e_{n,C}"]\\
 F_1 \arrow[r,"j"'] & C \,.
\end{tikzcd}
\end{equation*}
Suppose~$e_{n,C}$ also has every lift in dimension five. Then~$u$ has all lifts through dimension five, by stability of the right lifting property under pullback.

We claim that~$\tau_4u\colon\tau_4P\to F_1$ is an acyclic fibration. In a test of dimension~$j\le4$, the prescribed boundary has dimension at most three and is unchanged by~$\tau_4$. Since~$\tau_4F_1=F_1$, we can lift along~$u$ and project to~$\tau_4P$. For the test in dimension five, choose parallel representatives in~$P$ of the given parallel $4$-cells of~$\tau_4P$. Their images already agree in~$F_1$. Lift the identity of that image along~$u$. The resulting $5$-cell identifies the representatives in~$\tau_4P$. For~$n=4$ this argument simply uses uniqueness of parallel lifts in top dimension.

Naturality of the counit gives~$s\colon Q_nF_1\to P$ with~$us=e_{n,F_1}$ and~$vs=Q_nj$. Since~$\tau_4\tau_n\cong\tau_4$, we obtain a factorization in~$\T_4$
\begin{equation}\label{eq:factor-test}
 Q_4h\colon Q_4F_1\xrightarrow{\ \tau_4s\ }\tau_4P
 \xrightarrow{\ \tau_4((Q_n p)\circ v)\ }Q_4 B^2R\,.
\end{equation}
Here we identify~$\tau_4Q_n$ with~$Q_4$ only on~$F_1$ and~$B^2R$. The factorization requires no preservation of pullbacks by truncation.

Since~$\tau_4u$ is a weak equivalence,~\eqref{eq:zero} gives
\begin{equation*}
 [\tau_4P,B^4R]_{\T_4}\iso [F_1,B^4R]_{\T_4}=0\,.
\end{equation*}
By~\eqref{eq:factor-test}, precomposing the adjoint of~$\theta_{R,2}$ with~$Q_4h$ therefore gives zero. By naturality of~\eqref{eq:adj}, the corresponding diagrammatic class is~$(\Nd h)^*\theta_{R,2}$. It is nonzero by~\eqref{eq:detect}, since~$p(\beta)^2\ne0$. This contradiction proves the assertion. For the finite example take~$p=\id$ on~$B^2\F_2$.
\end{proof}

\clearpage
\section{How the cup square detects a missing lift}\label{sec:five}

Section~\ref{sec:transport} locates the first failed lift. We first give a general criterion for descent by measuring differences on parallel $4$-cells. The explicit construction in Sections~\ref{sec:faces}--\ref{sec:pairing} needs only the difference itself. Its nonzero value follows directly from a cycle of two simplices.

\subsection{Differences on parallel cells}

Let~$C\in\T_4$, put~$D=Q_4C$ and write~$e_4=e_{4,C}$. Define
\begin{equation*}
 I_C=\{(x,y)\mid x,y\text{ are parallel $4$-cells of }D,\ e_4x=e_4y\}\,.
\end{equation*}

\begin{proposition}\label{prop:difference}
For every abelian group~$A$ there is a sequence of abelian groups exact at the middle term
\begin{equation}\label{eq:exact}
 [C,B^4A]_{\T_4}\xrightarrow{\,e_4^*\,}[D,B^4A]_{\T_4}
 \xrightarrow{\,\delta\,} A^{I_C}\,,
 \qquad \delta[\Phi](x,y)=\Phi(x)-\Phi(y)\,.
\end{equation}
\end{proposition}
\begin{proof}
The object~$D$ is cofibrant since~$L_4$ is left Quillen and~$\Nd C$ is cofibrant. Thus every class in the middle term has a strict representative. The two hom-sets inherit addition from the abelian group object~$B^4A$, since products of fibrant objects compute derived products.

\emph{Independence of the representative.}
Choose a cylinder by factoring the fold map
\begin{equation*}
 D\amalg D\xrightarrow{(j_0,j_1)} Z\xrightarrow{\ \pi\ }D
\end{equation*}
with~$(j_0,j_1)$ a cofibration and~$\pi$ an acyclic fibration. Since~$D$ is cofibrant and~$B^4A$ is fibrant, this fixed cylinder computes homotopy classes. Let~$H\colon Z\to B^4A$ be a homotopy. For a parallel pair~$x,y$ we compare~$j_0z$ with~$j_1z$ simultaneously for~$z=x,y$. We will change their boundaries by the same cells.

Start with~$W_0(z)=j_0z$. At step~$i$, for~$0\le i\le3$, the cells~$W_i(x),W_i(y)$ are parallel, project to~$x,y$, and have the same boundaries as~$j_1x,j_1y$ in all dimensions below~$i$. Choose $(i+1)$-cells
\begin{equation*}
 s_i\colon j_1\partial_i^-z\longrightarrow\partial_i^-W_i(z)\,,\qquad
 t_i\colon\partial_i^+W_i(z)\longrightarrow j_1\partial_i^+z
\end{equation*}
over the respective identities in~$D$. The lower boundary agreement supplies parallel endpoints, so the choices exist by lifting against~$\pi$. The endpoints and prescribed images are independent of~$z$. With iterated identities understood, put
\begin{equation*}
 W_{i+1}(z)=s_i\paste i W_i(z)\paste i t_i\,.
\end{equation*}
The projection remains~$z$ by the unit laws. The outer $i$-boundaries now agree with those of~$j_1z$, as do all lower boundaries by globularity. For~$i<m<4$ we have
\begin{equation*}
 \partial_m^\pm W_{i+1}(z)=s_i\paste i\partial_m^\pm W_i(z)\paste i t_i\,,
\end{equation*}
so parallelism is preserved at each step. Thus~$W_4(z)$ and~$j_1z$ are parallel over~$z$, hence equal by the dimension-five test for~$\pi$. The cells~$s_i,t_i$ for~$i<3$ contribute zero under~$H$. Consequently
\begin{equation*}
 H(j_1z)=H(j_0z)+H(s_3)+H(t_3)\,.
\end{equation*}
Subtracting the two equations proves homotopy invariance. The difference map is additive.

\emph{Vanishing on the image.}
Take a cofibrant replacement~$r\colon P\twoheadrightarrow C$ by an acyclic fibration. Since~$D$ is cofibrant there is a lift~$f\colon D\to P$ with~$rf=e_4$. For~$(x,y)\in I_C$, $fx$ and~$fy$ are parallel over the same cell, hence equal by the dimension-five test for~$r$. A derived class from~$C$ to~$B^4A$ has the form~$[g]\circ[r]^{-1}$ for a strict map~$g\colon P\to B^4A$. Its pullback~$[gf]$ therefore has zero difference.

\emph{Descent.}
We factor~$e_4$ so that the second map has unique lifts in dimension four. Keep the $3$-skeleton of~$D$. For parallel $3$-cells~$a,b$ of~$D$ and any $4$-cell~$c\colon e_4a\Rightarrow e_4b$ in~$C$, take one $4$-cell
\begin{equation*}
 (a,b,c)\colon a\Rightarrow b\,.
\end{equation*}
In reflexive notation we identify~$(a,a,\one_{e_4a})$ with~$a$, including when~$a$ is itself an identity. Below level three composition is componentwise. At level three set
\begin{equation*}
 (a,b,c)\paste3(b,d,c')=(a,d,c\paste3c')\,.
\end{equation*}
Write~$T$ for this structure and~$t\colon T\to C$ for the projection to~$c$, equal to~$e_4$ in lower dimensions. The formulas respect the identity identifications. The strict laws hold on the boundaries in~$D$ and after projection to~$C$, which together determine a $4$-cell of~$T$.

To check that~$T$ is stricter, observe that for any strict $4$-category~$K$ a strict functor~$K\to T$ amounts to a pair
\begin{equation*}
 f\colon\sigma_3K\to\sigma_3D\,,\qquad g\colon K\to C\,,
 \qquad (\sigma_3e_4)f=\sigma_3g\,.
\end{equation*}
Indeed, each $4$-cell~$z$ must go to~$(f\partial_3^-z,f\partial_3^+z,gz)$, and this prescription respects both compositions and identities. By~\cite[Lemma 2.27]{C} we need only glue matching families on regular directed complexes~$U$ of dimension at most four. Apply the description to the closed atoms of~$U$. The~$g$-data glue uniquely in~$C$, and the~$f$-data glue uniquely on~$U_{\le3}$ in~$\sigma_3D$, using~$\sigma_3\Mol U\iso\Mol(U_{\le3})$~\cite[Corollary 2.22, Remark 2.26 and Lemma 2.28]{C}. The two amalgamations agree after projection on~$U_{\le3}$ by uniqueness. The same uniqueness on the $3$-skeleton of each closed $4$-face recovers its prescribed~$f$. Hence we obtain the unique amalgamation~$\Mol U\to T$.

We thus have a factorization in~$\T_4$
\begin{equation*}
 e_4\colon D\xrightarrow{\,q\,}T\xrightarrow{\,t\,}C\,,\qquad
 q(z)=(\partial_3^-z,\partial_3^+z,e_4z)\,.
\end{equation*}
The map~$q$ is the identity through dimension three and is surjective on $4$-cells by Proposition~\ref{prop:four} after truncation. That proposition gives the first four tests for~$t$ in dimensions zero through three. Existence and uniqueness of the triples give the tests in dimensions four and five. Thus~$t$ is an acyclic fibration.

The pairs identified by~$q$ are precisely those in~$I_C$. If~$\delta[\Phi]=0$, the common value of~$\Phi$ on each fibre defines~$\bar\Phi\colon T\to B^4A$. Identities have identity representatives. For~$j<4$ any representatives of $j$-composable triples are $j$-composable since~$q$ fixes their $j$-boundaries. At all levels~\mbox{$j\ge4$} the unit laws determine composition. Thus~$\bar\Phi$ is strict. In the homotopy category
\begin{equation*}
 \bigl([\bar\Phi]\circ[t]^{-1}\bigr)\circ[e_4]=[\bar\Phi]\circ[q]=[\Phi]\,,
\end{equation*}
which proves the remaining inclusion in~\eqref{eq:exact}.
\end{proof}

\subsection{Two simplices with a common boundary in chains}\label{sec:faces}

Write~$E=\Ns F_1$. By the monoid calculation in Lemma~\ref{lem:abelian}, a simplex of~$E$ is a nonnegative integral $2$-cocycle. It assigns a number~$z_{ijk}$ to each triangle, subject on every tetrahedron to
\begin{equation}\label{eq:cocycle}
 z_{ijk}+z_{ikl}=z_{ijl}+z_{jkl}\qquad(i<j<k<l)\,.
\end{equation}
Let~$\lambda$ be the normalized integral $2$-cocycle on~$E$ reading the label of a triangle. The Alexander--Whitney formula gives
\begin{equation}\label{eq:frontback}
 (\lambda\smile\lambda)(z)=z_{012}z_{234}
\end{equation}
on a $4$-simplex. We seek two simplices with the same normalized boundary, one with product~$1$ and the other with product~$0$.

Record a tetrahedron by its labels in the order~$012,013,023,123$. Put
\begin{equation*}
 L=(1,0,0,1)\,,\qquad P=(0,1,2,1)\,,\qquad M=(1,1,1,1)\,.
\end{equation*}
The three degeneracies of the triangle labelled~$1$ are
\begin{equation*}
 D_0=(0,0,1,1)\,,\qquad D_1=(0,1,1,0)\,,\qquad D_2=(1,1,0,0)\,.
\end{equation*}
We use the same letters for labelled simplices and, when composing, for their principal cells in~$Q_\omega F_1$. Brackets~$[\,\cdot\,]$ in chain formulas denote normalized simplicial chains.

Start with a simplex~$H$ having~$d_0H=d_3H$ and~$d_1H=d_2H$. These equalities cancel four of its five faces with their signs. Choose the remaining face~$d_4H=L$. For the second simplex~$W$ put~$L$ in position~$2$ and make every other face degenerate. The following labels implement these choices.
\begin{equation}\label{eq:triangles}
\begin{array}{c|cccccccccc}
 &012&013&014&023&024&034&123&124&134&234\\ \hline
 H&1&0&1&0&1&2&1&1&1&1\\
 W&0&1&0&1&1&0&0&1&1&0
\end{array}
\end{equation}
Indeed, deleting each vertex in turn gives
\begin{equation}\label{eq:faces}
\begin{array}{c|ccccc|c}
    &d_0&d_1&d_2&d_3&d_4&\text{normalized boundary}\\ \hline
 H  &M&P&P&M&L &[L]\\
 W  &D_1&D_2&L&D_0&D_1 &[L]
\end{array}
\end{equation}
Every entry in the five face columns satisfies~\eqref{eq:cocycle}, verifying that both rows of~\eqref{eq:triangles} are simplices. The face~$L$ is nondegenerate. Hence neither~$H$ nor~$W$ can be simplicially degenerate, as their normalized boundaries are nonzero. The difference
\begin{equation}\label{eq:cycle}
 \gamma=[H]-[W]\,,\qquad
 \partial\gamma=0\,,\qquad
 \langle\lambda\smile\lambda,\gamma\rangle=1
\end{equation}
is therefore a cycle with the required pairing. Under~\eqref{eq:detect} for~$R=\Z$ and~$a=1$, its class generates~$H_4(E;\Z)\iso\Z$, since~$\lambda$ pulls back the universal cocycle from~$K(\Z,2)$.

\subsection{From a cycle to parallel cells}\label{sec:parallel}

Equality of alternating boundaries discards the order of composition. We now recover that order. By Lemma~\ref{lem:free}, $Q_\omega F_1$ has a single object and only its identity arrow. The compositions~$\paste0$ and~$\paste1$ are everywhere defined and have a common unit, so interchange makes them a single commutative operation~$\oplus$. Write~$u,v$ for the triangles labelled~$1,2$, respectively. The triangle labelled~$0$ is degenerate and represents the unit. The generator~$v$ is distinct from~$u\oplus u$ in the free $2$-skeleton, although both evaluate to~$2$ in~$F_1$.

For a labelled $4$-simplex~$z$ write~$[ijk]_z$ for the cell of its triangle~$ijk$. In compositions we use iterated identities without further notation. The boundary formulas in~$Q_\omega F_1$ are
\begin{equation}\label{eq:oriental}
\begin{aligned}
 \partial_3^-z&=(d_1z\oplus[012]_z)\paste2(d_3z\oplus[234]_z)\,,\\
 \partial_3^+z&=(d_4z\oplus[034]_z)\paste2(d_2z\oplus[123]_z)
                       \paste2(d_0z\oplus[014]_z)\,.
\end{aligned}
\end{equation}
Here is a verification before evaluating the pastings. In the oriental the odd facets form the input and the even facets the output~\cite[§3.1.2, (OR2)]{G}. A triangle~$ijk$ expands the edge~$ik$ to~$ij,jk$. A tetrahedron~$ijkl$ replaces the two expansions~$(ikl,ijk)$ by~$(ijl,jkl)$, with the unused edges carried along. List the expansions of~$04$ in order. The two routes from the first bracketing to the last are
\begin{equation*}
\begin{aligned}
 (034,023,012)&\xrightarrow{d_1}(024,234,012)
                  =(024,012,234)\xrightarrow{d_3}(014,124,234)\,,\\
 (034,023,012)&\xrightarrow{d_4}(034,013,123)
 \xrightarrow{d_2}(014,134,123)\xrightarrow{d_0}(014,124,234)\,.
\end{aligned}
\end{equation*}
The middle equality in the first route interchanges the independent expansions of~$24$ and~$02$. At each arrow the two replaced triangles are the input of the indicated facet. The untouched triangle supplies its whisker. To check the gluings, write~$\langle\cdots\rangle$ for the union of the closed faces listed. In order of traversal the five pieces are
\begin{equation*}
\begin{aligned}
 U_1&=\langle0234,012\rangle\,,& U_3&=\langle0124,234\rangle\,,\\
 U_4&=\langle0123,034\rangle\,,& U_2&=\langle0134,123\rangle\,,&
 U_0&=\langle1234,014\rangle\,.
\end{aligned}
\end{equation*}
Their intersections are exactly the intermediate triangulations,
\begin{equation*}
\begin{aligned}
 U_1\cap U_3&=\langle024,234,012\rangle\,,\\
 U_4\cap U_2&=\langle034,013,123\rangle\,,\\
 (U_4\cup U_2)\cap U_0&=\langle014,134,123\rangle\,.
\end{aligned}
\end{equation*}
Thus both routes paste along full $2$-boundaries and cover their respective signed facets. Evaluating the edges at identities gives~\eqref{eq:oriental}.

\begin{proposition}\label{prop:explicit}
Put~$S=(P\oplus u)\paste2(M\oplus u)$. In~$Q_\omega F_1$ the cells
\begin{equation}\label{eq:pair}
 \boxed{\quad x=H\,,\qquad y=(W\oplus v)\paste2 S\quad}
\end{equation}
are parallel $4$-cells from~$S$ to~$(L\oplus v)\paste2 S$ and have equal counit values.
\end{proposition}
\begin{proof}
The input and output of a tetrahedron with labels~$(a,b,c,d)$ are the sums of the triangles with labels~$a,c$ and~$b,d$, respectively. Consequently
\begin{equation*}
 L\colon u\to u\,,\qquad P\colon v\to u\oplus u\,,\qquad
 M\colon u\oplus u\to u\oplus u\,.
\end{equation*}
Each~$D_i$ represents~$\one_u$ by simplicial degeneracy. In particular~$S$ runs from~$v\oplus u$ to~$u\oplus u\oplus u$. Substituting~\eqref{eq:triangles} and~\eqref{eq:faces} in~\eqref{eq:oriental} gives
\begin{equation*}
\begin{array}{c|cc}
 &\partial_3^-&\partial_3^+\\ \hline
 H&S&(L\oplus v)\paste2 S\\
 W&\one_u\paste2\one_u&\one_u\paste2 L\paste2\one_u
\end{array}
\end{equation*}
Thus~$W$ goes from~$\one_u$ to~$L$. Adding the identity on~$v$ and composing at level two with the identity on~$S$ gives exactly the two boundaries of~$H$. Their counit values agree because~$F_1$ has only identities above dimension two.
\end{proof}

\newpage
\subsection{Evaluation and the size of the cycle}\label{sec:pairing}

For~$n\ge4$ write~$x_n,y_n$ for the images of~\eqref{eq:pair} in~$Q_nF_1$. If~$A$ is an abelian group and~$\Phi\colon Q_4F_1\to B^4A$ is strict, let~$\eta_\Phi\in H^4(E;A)$ be the class obtained by restricting its diagrammatic adjoint to simplices. The two calculations are related by
\begin{equation}\label{eq:evaluation}
 \delta[\Phi](x_4,y_4)=\langle\eta_\Phi,\gamma\rangle\,.
\end{equation}
Indeed, on a labelled simplex~$z$ the unit of the adjunction uses the labelling of its faces by their principal cells in~$Q_4F_1$. Thus the restricted adjoint pulls the universal $4$-cocycle back to the cochain sending a $4$-simplex~$z$ to the value of~$\Phi$ on its principal cell after truncation. In~$y$ the identities on~$v$ and~$S$ contribute zero, so the difference is the evaluation of that cochain on~$[H]-[W]$. Since this is a cycle, we can compute with any cocycle representing~$\eta_\Phi$.

\begin{theorem}\label{thm:witness}
Let~$R$ be a commutative ring with unit, and let~$h_a\colon F_1\to B^2R$ take the generator to~$a\in R$. For every strict representative~$\Psi\colon Q_4B^2R\to B^4R$ of the adjoint of~$\theta_{R,2}$ one has
\begin{equation}\label{eq:unitdifference}
 \Psi\bigl((Q_4h_a)x_4\bigr)-\Psi\bigl((Q_4h_a)y_4\bigr)=a^2\,.
\end{equation}
For~$n,C,p,\beta$ as in Theorem~\ref{thm:first}, the parallel cells~$(Q_nj_\beta)x_n$ and~$(Q_nj_\beta)y_n$ have equal counit values. No $5$-cell joins them in either direction.
\end{theorem}
\begin{proof}
Put~$\Phi=\Psi\circ Q_4h_a$. By naturality of~\eqref{eq:adj} and Lemma~\ref{lem:restriction}, $\eta_\Phi$ is represented by the cup square of the cocycle~$a\lambda$ that multiplies each triangle label by~$a$. Now~\eqref{eq:evaluation} and~\eqref{eq:cycle} give~\eqref{eq:unitdifference}. In particular the difference is~$1$ for~$R=\Z$ and~$a=1$.

For the second assertion set~$a=p(\beta)$, so~$pj_\beta=h_a$. Parallelism and equality after applying the counit follow from Proposition~\ref{prop:explicit} by naturality. A $5$-cell in either direction would identify the two images under
\begin{equation*}
 Q_n C\xrightarrow{\,Q_n p\,}Q_n B^2R
 \longrightarrow \tau_4Q_n B^2R\iso Q_4 B^2R\,.
\end{equation*}
By naturality of~$\tau_4\tau_n\iso\tau_4$ these images are~$(Q_4h_a)x_4$ and~$(Q_4h_a)y_4$, contradicting~\eqref{eq:unitdifference} since~\mbox{$a^2\ne0$}. For~$n=4$ the test already asks for equality. In every case the identity on the common counit value has no lift with this boundary.
\end{proof}

In fact~\eqref{eq:evaluation} exhibits a split surjection
\begin{equation*}
 [Q_4F_1,B^4A]_{\T_4}\longrightarrow A\,,\qquad
 [\Phi]\longmapsto\delta[\Phi](x_4,y_4)\,.
\end{equation*}
Fix the integral class~$\alpha=(Q_4h_1)^*[\Psi]$ of difference~$1$ from Theorem~\ref{thm:witness}. For~$b\in A$ let~$f_b\colon\Z\to A$ take~$1$ to~$b$. Then~$b\mapsto[B^4f_b]\circ\alpha$ is an additive section natural in~$A$. By Proposition~\ref{prop:difference}, every nonzero element of this summand obstructs descent.

\newpage
The pair~\eqref{eq:pair} is independent of the coefficients. The minimum size of a detecting cycle depends on them. We count the distinct nondegenerate simplices with nonzero coefficient in a normalized chain.

\begin{proposition}\label{prop:minimum}
Let~$A$ be a nonzero abelian group. Among normalized $4$-cycles in~$E$ with coefficients in~$A$ on which the integral cocycle~$\lambda\smile\lambda$ evaluates nontrivially in~$A$, the minimum support size is one if~$A$ has an element of order two, and two otherwise.
\end{proposition}
\begin{proof}
For any~$0\ne b_0\in A$, the cycle~$b_0\gamma$ has support two and evaluation~$b_0$ by~\eqref{eq:cycle}. We first exclude a single simplex over~$\Z$.

Suppose that~$\partial[z]=0$ over~$\Z$. Write~$(a,b,c,d,e,f,g,h,i,j)$ for the labels of~$z$ in the order of~\eqref{eq:triangles}, with~$a,j>0$. Its faces are
\begin{equation*}
 (g,h,i,j),\quad(d,e,f,j),\quad(b,c,f,i),\quad(a,c,e,h),\quad(a,b,d,g)\,.
\end{equation*}
A degenerate tetrahedron has one of the forms~$(0,0,t,t)$, $(0,t,t,0)$ or~$(t,t,0,0)$. Thus a tetrahedron with both outside entries positive is nondegenerate.

If~$d_4z$ is degenerate, then~$b=a$ and~$d=g=0$. On~$d_0z$ equation~\eqref{eq:cocycle} gives~$i=h+j>h$. The face~$d_2z$ is therefore nondegenerate. It cannot equal~$d_1z$ by its first entry or~$d_3z$ by its last. This contradicts cancellation. Reverse the labels by~$z^\prime_{ijk}=z_{4-k,4-j,4-i}$. This reverses every tetrahedral tuple, preserving~\eqref{eq:cocycle} and degeneracy. The face index~$i$ becomes~$4-i$ with the same parity, so~$\partial[z^\prime]=0$ as well. This rules out a degenerate~$d_0z$.

The two outside faces must now cancel the two odd faces, leaving~$d_2z$ degenerate. If~$d_0z=d_1z$ and~$d_4z=d_3z$, then~$g=d$ and~$g=h$. Equation~\eqref{eq:cocycle} on the outside faces yields~$b=a$ and~$i=j$. In the other matching, $d_0z=d_3z$ and~$d_4z=d_1z$ give~$g=a=d$ and~$i=e=b$, whence~$b=a$ by the equation on~$d_4z$. In both cases~$b,i>0$, contradicting degeneracy of~$d_2z$. This proves the integral assertion.

Now suppose~$b_0[z]$ is a cycle with nonzero evaluation. By~\eqref{eq:frontback} the product~$z_{012}z_{234}$ is nonzero. Each nonzero integer coefficient of~$\partial[z]$ annihilates~$b_0$. There is at least one such coefficient, and each lies between~$-2$ and~$3$. Thus~$b_0$ has order two or three. Order three would force a coefficient~$3$, so~$d_0z=d_2z=d_4z$ would be a common nondegenerate face. Comparing the three tuples shows that all labels except possibly~$e$ coincide. Equation~\eqref{eq:cocycle} on~$d_1z$ forces~$e$ to agree as well. All five faces then coincide, giving coefficient~$1$, a contradiction.

Conversely, let~$b_0$ have order two. In the order of~\eqref{eq:triangles} take
\begin{equation*}
 Z=(1,0,1,0,0,1,1,0,0,1)\,.
\end{equation*}
Its faces are~$(L,D_0,D_1,D_2,L)$, so~$\partial[Z]=2[L]$ in integral normalized chains. Hence~$b_0[Z]$ is a cycle, and its evaluation is~$b_0$ by~\eqref{eq:frontback}.
\end{proof}

\clearpage
\defbibnote{versions}{Where an arXiv version is specified, theorem and section numbers refer to that version.}
\AtNextBibliography{\raggedright}
\setlength{\bibitemsep}{0.65\baselineskip}
\printbibliography[prenote=versions]
\end{document}